\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={The largest non-Frankl-complete families on seven elements},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl-completeness, union-closed sets, extremal set theory, computer-assisted proof}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}

\newcommand{\rev}{782435c10c801c827ce650c4c2587f2c34072637f697d10e9ea1824675dbd7e7}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries The largest non-Frankl-complete families\\[3pt]on seven elements}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 30 December 2026\par
\noindent{\small Southwest Petroleum University \enspace $\cdot$ \enspace
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\smallskip
\newcommand{\ep}{\varnothing}
\begin{abstract}
Given seven marked elements, how many subsets can we prescribe while
still allowing a finite union-closed extension in which every mark
occurs in fewer than half the sets? We obtain a maximum of 28, with
one extremal family up to relabelling. Its row masks, written in decimal, are
$0$ and the integers from $101$ to $127$. The computer-assisted proof
uses integer weights and downward flows to certify all but one of
$4{,}567{,}418$ candidates. We construct an extension with $168{,}385$
sets for the remaining family. If ties are allowed and we count the
actual sets contained in the seven marks, we find seven types at 28,
and the only larger counts are 32, 64 and 128.
\end{abstract}
\noindent\textbf{Status.} Primarily AI-generated with OpenAI Codex.
Human checking and understanding are partial. There has been no
independent human peer review. The enumeration is outside Lean.

\section{A maximum on a specified set of elements}
Let $V$ be a set of $n$ marks. Call $B\subseteq 2^V$
\emph{Frankl-complete} (FC) on $V$ if every finite union-closed
family $H$ of finite sets containing $B$ has some $i\in V$ with
\[
 b_i(H):=2|\{X\in H:i\in X\}|-|H|\ge0.
\]
Union-closure means that the union of any two members is a member.
Arbitrarily many additional elements are permitted. A member is a
\emph{row}, internal if it is a subset of $V$. We write
$M_n=\max\{|B|: B\text{ is non-FC on }V\}$ for $n\ge2$. Number marks
starting at zero and denote a row $X$ by its mask $\sum_{i\in X}2^i$,
written in decimal.

\begin{theorem}\label{main}
On seven marks $M_7=28$. Up to permutations of the marks the only
maximizer is
\begin{equation}\label{special}
 B_*=\{0\}\cup\{101,102,\ldots,127\}.
\end{equation}
\end{theorem}
The two highest bits occur together in every nonempty row, and the
five remaining bits encode an integer at least five. In particular
$B_*$ is union-closed. An element outside $V$ may occur in more than
half the rows of an extension. Thus this problem leaves the general
union-closed sets conjecture open.

For an application, let $P$ be any finite prescription, possibly
with outside elements. Count all unions of rows of $P$ lying in $2^V$,
including the empty union, to obtain a family $B$. If $|B|\ge28$ and
$B$ is not isomorphic to~\eqref{special}, then every union-closed
extension $H$ of $P$ satisfies
\[
 2|\{X\in H:i\in X\}|\ge |H\cup\{\ep\}|\qquad\text{for some }i\in V.
\]
Indeed $H\cup\{\ep\}$ contains $B$. In particular the majority is
strict if $H$ omits the empty row.

\section{Face tests and an explicit lower bound}
Poonen's criterion~\cite{poonen,errata} uses weights on the marked
elements. For related computational approaches see Pulaj~\cite{pulaj}
and the verified classification on six elements by Mari\'c, Vu\v{c}kovi\'c
and \v{Z}ivkovi\'c~\cite{six}. We use the single-face form
of the test~\cite[Theorems 1 and 2]{flow}. Here is the precise input
to the computation.

For $i\in V$, let $R_i$ be the upward closure in $2^{V\setminus\{i\}}$
of the rows $X\setminus\{i\}$ with $i\in X\in B$. A test has all
rows avoiding $i$ and, on the other face, rows $X\cup\{i\}$ for
$X\in D$, where $D$ is any increasing family containing $R_i$.
It contains $B$ and is union-closed. Put
\[
 h=|D|,\qquad d_j=2|\{X\in D:j\in X\}|-h\quad(j\ne i).
\]
Each $d_j$ is nonnegative by the injection adjoining $j$.
The score at weights $q\ge0$ is the scalar product of $q$ with
the test biases,
\begin{equation}\label{score}
 S_i(D,q)=q_i(h-2^{n-1})+\sum_{j\ne i}q_j d_j .
\end{equation}
We use the following two equivalent ways to decide the question.
\begin{itemize}
\item $B$ is FC if and only if there exists a nonzero $q\ge0$
with $S_i(D,q)\ge0$ for every $i$ and every admissible $D$.
\item $B$ is non-FC if and only if there exists a single positive
vector $q$ such that for each $i$ there is some admissible $D_i$
with $S_i(D_i,q)<0$.
\end{itemize}
In the second statement the choice of $D_i$ can depend on $i$.
The two certificates cannot coexist. Indeed if $p$ passed all tests,
choose $i$ maximizing $p_i/q_i$. In direction $i$ the nonnegative
off-diagonal entries give
$S_i(D_i,p)\le (p_i/q_i)S_i(D_i,q)<0$.
The existence part of this alternative uses~\cite{flow}. In the
pinned source see \sid{CompleteTest} and \sid{FaceAlternative}.

For $B_*$, choose $D_i=R_i$ and $q=(66,66,69,69,69,103,103)$.
The seven scores, in order, are
\[
                  -2,\quad-2,\quad-21,\quad-16,\quad-16,\quad-1,\quad-1.
\]
This obstruction is also given in \sid{SevenObstruction}, using
indices from one. The empty row does not affect the test.

\paragraph{An extension one can count directly.}
Take $B_*$ without exterior labels. For each direction $i$ form
$c_i$ copies of its test, where
\[
                  c=(31,31,91,155,155,722,722).
\]
Assign to each $i$ a separate group of $\lfloor\log_2 c_i\rfloor+1$
fresh labels. For copy $a$, $1\le a\le c_i$, give every row all
labels except those in mask $a$ of group $i$. Include also the full
marked cube carrying all labels. The resulting family is union-closed.
Omission masks intersect under union. Within a group their intersection
is empty or still in range, and between groups it is empty. Unions
with unlabelled rows stay in their original test. Every exterior
label set used for a copy is nonempty, and they are all distinct.
Counting gives
\[
 |H|=28+128+\sum_i c_i(64+|R_i|)=168385,\qquad
 b(H)=(-15,-15,-1,-1,-1,-1,-1).
\]
Here $b(H)$ lists the seven marked biases only. This verifies the
lower bound without invoking the alternative.

\section{Reducing the upper bound to a finite list}
Suppose $|B|\ge28$ and all marks are below half in an extension.
Adjoin all unions and the empty row to $B$. This preserves failure,
as one may adjoin the empty row to the extension. We continue to
write $B$ for the resulting family. A singleton would force a mark
to occur at least half the time by adjoining it to every row missing
it. For a pair, adjoining it injects the rows missing both into the
rows containing both. Thus the two biases sum to a nonnegative
number. Neither type of short row is possible.

For any subset $T$ of the marks, the rows \emph{contained in} $T$
must be non-FC on $T$ by the same extension. The quarter bound
of~\cite{quarter}, strict above $1/4$ and inclusive from five marks
onward, gives the following initial caps, counting the empty row.
\[
\begin{array}{c|rrrr}
 |T| &3&4&5&6\\ \hline
 |B\cap2^T|\text{ at most}&2&4&7&15
\end{array}
\]
Only these four small bounds are needed. A separate calculation in
Section~\ref{smaller} also supplies them.

\paragraph{The lower section.}
On six marks enumerate union-closed families containing the empty
row and having 6 through 14 nonempty rows, subject to the caps and
the ban on short rows. Insert new masks in decreasing order. The
union of a new row with any earlier nonempty row is strictly larger
in mask order than the new row. Require this union to be present
already. This condition is necessary at every step and preserves
closure. Check the caps on four and five marks at insertion. The
cap on three marks follows from the ban on short rows.

Recording families with columns in nondecreasing order of frequency,
and identifying permutations among ties, gives 15,247 classes.
Certificates described in Section~\ref{certificate} prove FC for
14,236 of them, including every case of size 15. Retain the other
1,011 classes with all their labellings. This proves the reduced cap
14 on six marks, since smaller families outside the search meet it
automatically. The retained list need not consist entirely of failures.

\paragraph{The upper section.}
Choose the positive vector in the negative alternative, and a mark
$i$ of minimum weight. Write $A$ for the lower section avoiding $i$
and $U$ for the upper section with $i$ removed. Thus $|A|\le14$ and
$|U|\ge14$. For a negative test at $i$ we have $U\subseteq R_i\subseteq D$.
Divide~\eqref{score} by $q_i$ and use $q_j/q_i\ge1$ and $d_j\ge0$.
\begin{equation}\label{edge}
                  h+\sum_{j\ne i}d_j<64,\qquad h\ge14 .
\end{equation}
An increasing family is specified by two increasing sections, the
first contained in the second. Starting with the two families on zero
marks gives all $7{,}828{,}354$ increasing families on six marks.
Of these, $85{,}476$ satisfy~\eqref{edge}. Each has at most 21 rows,
none empty. Hence $|A|\ge7$, as required to use the lower list.

For each retained $D$, enumerate union-closed $U\subseteq D$ with
at least 14 rows by removing masks in increasing order of deletion.
A row $x$ may be deleted precisely when the union of its remaining
proper subrows is different from $x$. Indeed if their union is $x$,
use a shortest such expression. Joining all but the last term gives
a proper subrow present by closure, yielding a two-row witness
against the deletion. The converse is immediate. For completeness,
fix a target $U$. When removing the next missing row $x$, every
proper subrow still present belongs to $U$, since its mask is
smaller than $x$. These subrows cannot generate $x$ by closure
of $U$. Thus there is a valid path to each target. We record upper
sections in nondecreasing column order. All relabellings of $D$
occur in the search, so this retains every class.

\begin{center}
\begin{tabular}{lrrrrrrrr}
\toprule
$|U|$&14&15&16&17&18&19&20&21\\
\midrule
Classes&1803&1179&587&259&92&30&7&1\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Combining two lists.}
Fix one labelling of each upper class. Try all labellings of every
retained $A$ with $|A|+|U|\ge28$. Require $x\cup y\in U$ whenever
$x\in A$ and $y\in U$. For each one-mark deletion, keep the rows
avoiding that mark. If there are at least seven such rows require
membership in the retained six-mark list. Smaller sections require
no test. These are necessary conditions. To identify copies, sort
columns by degree and minimize the family mask $\sum_{x\in B}2^x$
over permutations within ties. This uses all possible alignments of
the two sections, even when they have different automorphisms.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Rows&28&29&30&31&32&33\\
\midrule
Candidates&3,505,442&874,466&162,391&22,789&2,216&114\\
\bottomrule
\end{tabular}
\end{center}
No larger size survives. We must now show that the list, which is
allowed to overcount failures, contains only one non-FC family.

\section{Checking the positive certificates}\label{certificate}
Fix $i$ and $q$. Each admissible $D$ is obtained from the full
upper face by deleting a downset $E$ disjoint from $R_i$. The
score for the full cube is zero. Thus passing the test amounts to
\[
 \sum_{X\in E} w_i(X)\le0,\qquad
 w_i(X)=q_i+\sum_{j\ne i}q_j(2{\bf1}_{j\in X}-1).
\]
On vertices outside $R_i$, send each positive value to subsets,
using each negative vertex at most to its capacity $-w_i(X)$.
Every downset containing the source of a payment contains its
destination. Such an allocation therefore certifies every test
in the direction at once. One can try a direct allocation first.
If that fails, discard it and use a network with arcs going down
along single-bit deletions. The supersource supplies the positive
values, the negative values give capacities to the sink, and the
downward arcs have capacity at least the total supply. A flow
saturating the supply proves the assertion by decomposition into
paths. Only successful allocations are used to discard candidates.

The checker first tries the integers
\[
 q_i=\min\{48,\max\{32,|\{X\in B:i\in X\}|+|R_i|\}\}.
\]
They pass for $4{,}561{,}673$ of the $4{,}567{,}418$ candidates.
The \src{fc/seven_density.weights}{weight file} supplies another
5,744 records on seven marks and the 14,236 used on six marks.
Each gives the dimension, the family mask in hexadecimal and the
decimal weights in that labelling. The checker validates the weights
before identifying the isomorphism class. It rejects repeated or
unused records. Each weight is at most $10^{13}$, so total supply
is at most $64\cdot7\cdot10^{13}<2^{63}$.

The sole remaining class is checked to be~\eqref{special}. Any
initial failure of size at least 28 must coincide with its enlarged
family, since the latter still has just 28 rows. This proves
Theorem~\ref{main} subject to the finite calculation.

\section{A separate calculation through six marks}\label{smaller}
We give details because the equality question with ties needs the
maximizers as well as the bounds. The following table counts
isomorphism classes. A floor is the minimum total size searched.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$n$&Floor&Caps&Tested&Non-FC&$M_n$&Maximizers\\
\midrule
3&1&1&2&2&2&1\\
4&1&3&5&5&4&1\\
5&4&13&49&20&7&3\\
6&14&310&3498&2&14&2\\
\bottomrule
\end{tabular}
\end{center}

Again take a mark of least weight in the negative alternative.
With $r=n-1$ the resulting $D$ satisfies $h+\sum d_j<2^r$.
In fact $h<2^r/3$. To see this, $\sum d_j$ is the number of edges
crossing the boundary of $D$, since $D$ is increasing. Write
$\phi(z)$ for the minimum edge boundary at density $z$, normalized
by the number of vertices. The binary edge theorem~\cite{hart}
gives the minimum on an initial binary segment. By complementation
and by splitting the segment at a half cube,
\[
 \phi(z)=\phi(1-z),\qquad
 \phi(z)=z+\tfrac12\phi(2z)\quad(0\le z\le1/2).
\]
For dyadic $z$, $\phi(z)\ge z$ up to $2/3$ and $\phi(z)\ge2z$
up to $1/3$. Indeed induct simultaneously on the denominator.
The first inequality is immediate up to $1/2$, and on
$[1/2,2/3]$ use $1-z+\phi(2z-1)/2$ with the second inequality.
For the second use the first at $2z$. The base cases are immediate.
Thus for $z\ge1/3$ symmetry gives $\phi(z)\ge1-z$, contradicting
the strict score bound if $z=h/2^r$.

Any such $D$ extends to an increasing family of exactly
$\lfloor2^r/3\rfloor$ rows by adding maximal missing rows. These
larger families are the caps in the table. Generate their bitwise
complements as downsets in increasing mask order, requiring every
immediate predecessor of each new row. Start with the only possibility
$\{0\}$ on two marks. For each lower representative from the preceding
stage try all subsets of all caps above it in the same coordinates.
The lower section is large enough for the preceding list. It contains
the empty row, and for the step to six the size is at least
$14-\lfloor32/3\rfloor=4$. Test size, absence of short rows, closure
and all other one-column deletions against the preceding size bound
and, when at or above its floor, that list.

After deduplication, solve the face alternatives on each candidate
with \src{fc/solve.py}{the solver} and check each integer certificate
with \src{fc/verify.py}{the separate verifier}. The latter uses
the equivalent edge-capacity formulation of~\cite{flow} for positive
certificates. For negative ones it checks both the scores and that a
positive integer combination of the test biases is strictly negative
in every coordinate. Each stage gives examples at or above its floor,
so no maximizer is omitted. The three- and four-mark maxima are
$\{0,7\}$ and $\{0,13,14,15\}$. Those on five and six marks appear
in the next section.

\section{If equality at half is permitted}
Now prescribe the \emph{actual} internal family $P=H\cap2^V$
and assume $b_i(H)\le0$ for all $i\in V$. Merely asking for
containment would allow taking the full cube, with all biases zero.
For disjoint grounds the product of two families means all unions
of a row from each. A free factor is the full cube on some marks.

\begin{theorem}\label{ties}
If $|V|=7$, then $|P|\le28$ or $|P|\in\{32,64,128\}$. The following
table lists all seven types at 28 up to permutations. Multiply each
entry by the free factor on the remaining marks.
\begin{center}
\begin{tabular}{cll}
\toprule
Marks used & Internal masks before adding the free factor & Choices\\
\midrule
5 & $\{0,x,27,\ldots,31\}$ & $x=19,23,26$\\
6 & $\{0,x,52,\ldots,63\}$ & $x=47,51$\\
6 & $(\{0,13,14,15\}\times 2^{\{4,5\}})\setminus\{16,32\}$ & one\\
7 & $B_*$ & one\\
\bottomrule
\end{tabular}
\end{center}
More generally, if at most seven marks lie outside all singleton
and pair rows of $P$, the only possible densities $|P|/2^{|V|}$
above $7/32$ are $1/4,1/2,1$. Equality at $7/32$ has the same
list with the free factors adjusted to the available marks.
\end{theorem}

\begin{proof}
We use the short-row criterion of~\cite{bias}. Its necessary
conditions say that deletion of any singleton or pair row from
each row preserves membership in $P$, and that $P_0=P\cap2^W$
is non-FC on the set $W$ of marks in no such row. See also
\sid{PatternCriterion}. To see the deletion condition, the
injections adjoining a singleton or pair must be bijections because
all marks are at or below half. This gives deletion on every row
containing the short row. In the pair case, a row containing just
one endpoint can first be enlarged by union with the pair.
All covered marks tie. The residual non-FC assertion uses the
strict gain in~\cite{bias}.

Singleton marks give free factors by deletion and union. After
removing them, the remaining pair rows are disjoint. Otherwise
deleting one from another produces a singleton. Write $t$ for
the number of these blocks and $w=|W|$. Over the empty row on $W$,
only whole blocks can occur, since one could remove the other
blocks to expose a singleton. If $P_0$ has no nonempty row, $P$
is empty or exactly the free factor times the binary choices of
whole blocks. The nonzero density is $2^{-t}$.

Otherwise $w\ge3$. After deleting all blocks the remaining row
lies in $P_0$. Each nonempty row there has at most $4^t$ lifts
after the free factor has been suppressed. As $P_0$ remains
non-FC after adjoining the empty row, the number of nonempty rows
is at most $M_w-1$. Consequently
\begin{equation}\label{density}
 \frac{|P|}{2^{|V|}}\le
 \frac{2^t+(M_w-1)4^t}{2^{w+2t}}
 =\frac{M_w-1+2^{-t}}{2^w}.
\end{equation}
Equality requires an empty row, a maximizing $P_0$ and full lifts
of all its nonempty rows. For $5\le w\le7$ the right side is
at most $7/32$, with equality only for $t=0$. The first, second
and fourth lines now follow from Section~\ref{smaller} and
Theorem~\ref{main}. For $w=3,4$ and $t=0$ the density is at most
$1/4$ and a multiple of $1/16$. If $t\ge1$, the bound is at most
$3/16$ for $w=3$ and $7/32$ for $w=4$. In the latter case equality
requires $t=1$ and the four-mark maximizer. Full lifts of its
nonempty rows and the two choices over its empty row give the
third line.

Every maximizer has an extension making all its own marks strictly
deficient. It has no additional internal rows by maximality.
For the exceptional third line take such an extension of the
four-mark maximizer, form the product with the full cube on a fresh
pair and remove the two new singleton rows. No singleton is a union
of other rows, so closure persists. Each new mark loses one occurrence
as the size drops by two, and still ties. An old bias $b$ becomes
$4b+2<0$. Free factors preserve signs and give ties on all new
marks. The seven types are distinct, as can be seen by removing
singleton factors and checking permutations on each remaining
ground. Finally 32, 64 and 128 are attained on seven marks using
two, one or zero pair blocks and making all other marks free.
\end{proof}

\paragraph{Explicit examples.}
The construction in Section~2 works also on the smaller maximizing
families. The table gives the number of copies per direction using
the first nonempty mask to identify each base. For the four-mark
base perform the pair operation in the proof. The final column counts
all rows after extending to seven marks, including exterior rows.
A zero multiplicity needs no labels.
\begin{center}
\begin{tabular}{rrlr}
\toprule
Base marks&Mask&Copies&Total rows\\
\midrule
4&13&$3,3,8,8$&2,044\\
5&19&$32,32,33,38,72$&17,988\\
5&23&$8,8,16,16,23$&6,148\\
5&26&$0,3,3,8,8$&2,044\\
6&47&$18,18,96,96,206,235$&57,986\\
6&51&$3,3,9,9,34,34$&8,184\\
7&101&$31,31,91,155,155,722,722$&168,385\\
\bottomrule
\end{tabular}
\end{center}
These are witness sizes. Their minimality is not asserted.

\section{Reproduction and scope}
All links to code refer to the \tree{} at revision
\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{782435c10c801c82}}.
The \src{fc/seven-density.md}{research note} describes the
\src{fc/check_seven_density.cpp}{C++ checker}, the
\src{fc/check_density.py}{smaller search} and the
\src{fc/check_seven_traces.py}{explicit expansion}.
The SHA-256 digest of \src{fc/seven_density.weights}{the weight file} is\\
{\small\texttt{06fc6c30f86e22b1cf124da2a20fd2086e76a4efcce82805bcb053327f5f765f}.}

From the repository root, using Bash, Python 3.10 or newer and a
C++20 compiler with unsigned 128-bit integers, run
\begingroup\small
\begin{verbatim}
set -eo pipefail
python3 -IBS fc/check_density.py | diff -u fc/check_density.txt -
g++ -std=c++20 -O3 -Wall -Wextra -Werror fc/check_seven_density.cpp -o ./seven
./seven fc/seven_density.weights | diff -u fc/check_seven_density.txt -
python3 -IBS fc/check_seven_traces.py | diff -u fc/check_seven_traces.txt -
\end{verbatim}
\endgroup
The last script expands the actual rows, checks the biases and
compares all permutations of the traces. The separate Lean modules
prove the test, the lower obstruction and the quarter bound.
The upper enumeration, the smaller search and the classification
in Theorem~\ref{ties} are outside Lean. OpenAI Codex developed the
arguments and generated most of the text, code and formal proofs.
Human checks and understanding cover only part of this work.
This preprint has not undergone independent human peer review.

\end{document}